\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Graph Coloring: Greedy Degree Bounds, Bipartite Two-Colorability, Brooks-Style Slack Reduction, and the Mycielski Construction in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{GraphColoring.lean}, namespace \texttt{GraphColoring}) of foundational theorems in finite simple graph coloring theory. Representing finite undirected graphs on $\mathrm{Fin}\,n$ via irreflexive, symmetric Boolean adjacency predicates, we machine-check: (i) the pigeonhole principle, proper $k$-colorings, complete graphs, and the clique-number lower bound $\omega(G) \le \chi(G)$; (ii) the degeneracy coloring bound proving that every $d$-degenerate graph is $(d+1)$-colorable, yielding the greedy $(\Delta + 1)$-coloring theorem and a Brooks-style slack reduction showing that if every connected component of a graph of maximum degree at most $d \ge 1$ contains a vertex of degree strictly less than $d$, then the graph is $d$-colorable; (iii) the equivalence of bipartiteness, $2$-colorability, absence of odd-length closed walks, and absence of simple odd cycles, together with the corollary that every finite forest is $2$-colorable and a concrete analysis of the $5$-cycle $C_5$; and (iv) the Mycielski construction $M(G)$ on $2n + 1$ vertices, proving that it preserves triangle-freeness and increases the chromatic number by exactly $1$, and iterating it from $K_2$ to obtain triangle-free graphs of vertex count $3 \cdot 2^t - 1$ and exact chromatic number $t + 2$, establishing arbitrarily high chromatic number among triangle-free graphs. All 28 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{zero\_colorable\_iff\_empty} using none).
\end{abstract}


\section{Introduction}
Proper vertex coloring connects local degree constraints, global parity obstructions, and explicit combinatorial constructions that separate the clique number $\omega(G)$ from the chromatic number $\chi(G)$. On the upper-bound side, greedy coloring gives $\chi(G) \le \Delta(G) + 1$, refined by degeneracy bounds \cite{szekeres1968} and Brooks-style degree-slack arguments \cite{brooks1941,diestel2017}. For $k = 2$, K\"onig's characterization \cite{konig1936} identifies $2$-colorable graphs with graphs containing no odd cycle. For larger $k$, Mycielski's construction \cite{mycielski1955} proves that excluding triangles imposes no upper bound on $\chi(G)$ whatsoever.

This manuscript accompanies a single-file Lean~4.37.1 formalization (\texttt{GraphColoring.lean}, 1{,}337 lines, 53{,}783 bytes, namespace \texttt{GraphColoring}) with zero Mathlib or external dependencies. Every definition and theorem is checked directly by the Lean~4.37.1 kernel; the verbatim verification output and 28-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Simple Finite Graphs, Proper Colorings, and Clique Bounds}

We work with finite undirected simple graphs on vertex set $\mathrm{Fin}\,n$, where $n \in \mathbb{N}$.

\begin{lemma}[Finite Counting and Pigeonhole Principle]
\leavevmode
\begin{enumerate}
\item For any decidable type $\alpha$ and lists $xs, ys$ over $\alpha$, if $xs$ has no duplicates and every element of $xs$ belongs to $ys$, then $|xs| \le |ys|$ (\texttt{nodup\_subset\_length\_le}).
\item Every injection $f : \mathrm{Fin}\,m \to \mathrm{Fin}\,n$ implies $m \le n$ (\texttt{card\_le\_of\_inj}), and every $f : \mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$ has distinct $i, j$ with $f(i) = f(j)$ (\texttt{pigeonhole}).
\item If $L$ is a list of colors in $\mathrm{Fin}(d+1)$ of length $|L| \le d$, then there exists $c \in \mathrm{Fin}(d+1)$ with $c \notin L$ (\texttt{exists\_free\_color}).
\end{enumerate}
\end{lemma}

\begin{definition}[Simple Graph, Degrees, and Colorings]
A \emph{simple graph} $G$ on $\mathrm{Fin}\,n$ (\texttt{SimpleGraph n}) is a Boolean adjacency predicate $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathsf{Bool}$ satisfying irreflexivity ($\mathrm{adj}(v, v) = \mathsf{false}$) and symmetry ($\mathrm{adj}(u, v) = \mathrm{adj}(v, u)$).
\begin{itemize}
\item The \emph{degree} $\deg_G(v)$ (\texttt{SimpleGraph.deg}) counts neighbors of $v$ in $\mathrm{Fin}\,n$, the \emph{induced degree} $\deg_{G,S}(v)$ (\texttt{SimpleGraph.subsetDeg}) restricts neighbors to a Boolean subset $S : \mathrm{Fin}\,n \to \mathsf{Bool}$, and the \emph{maximum degree} $\Delta(G)$ (\texttt{SimpleGraph.maxDeg}) is the maximum of $\deg_G(v)$ over $v \in \mathrm{Fin}\,n$ (with $\Delta(G) = 0$ if $n = 0$).
\item A function $c : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$ is a \emph{proper $k$-coloring} (\texttt{IsProperColoring G c}) if $\mathrm{adj}(u, v) = \mathsf{true} \implies c(u) \ne c(v)$. We say $G$ is \emph{$k$-colorable} (\texttt{Colorable G k}) if such a $c$ exists.
\item $G$ has a \emph{$k$-clique} (\texttt{HasClique G k}) if there is an injection $f : \mathrm{Fin}\,k \to \mathrm{Fin}\,n$ mapping distinct indices to adjacent vertices. $G$ is \emph{triangle-free} (\texttt{TriangleFree G}) if $\mathrm{adj}(u,v) = \mathsf{true} \land \mathrm{adj}(v,w) = \mathsf{true} \implies \mathrm{adj}(u,w) = \mathsf{false}$.
\end{itemize}
\end{definition}

Basic characterizations are proved directly: $G$ is $0$-colorable iff $n = 0$ (\texttt{zero\_colorable\_iff\_empty}, proved without any axioms), $G$ is $1$-colorable iff it has no edges (\texttt{one\_colorable\_iff\_edgeless}), and triangle-freeness is equivalent to having no $3$-clique (\texttt{triangleFree\_iff\_not\_hasClique\_three}).

\begin{theorem}[Clique-Number Lower Bound]
If $G$ contains a $k$-clique and is $m$-colorable, then $k \le m$ (\texttt{clique\_le\_chromatic}). In particular, the complete graph $K_n$ (\texttt{completeGraph n}) is $n$-colorable but not $k$-colorable for any $k < n$ (\texttt{completeGraph\_not\_colorable\_lt}).
\end{theorem}
\begin{proof}
Composing the clique embedding $f : \mathrm{Fin}\,k \to \mathrm{Fin}\,n$ with a proper coloring $c : \mathrm{Fin}\,n \to \mathrm{Fin}\,m$ yields an injection $\mathrm{Fin}\,k \to \mathrm{Fin}\,m$, since distinct clique vertices are adjacent and receive distinct colors. By \texttt{card\_le\_of\_inj}, $k \le m$.
\end{proof}

\section{Degeneracy, Greedy Coloring, and Brooks-Style Slack Reduction}

\begin{definition}[Degeneracy]
A graph $G$ on $\mathrm{Fin}\,n$ is \emph{$d$-degenerate} (\texttt{IsDegenerate G d}) if every nonempty subset $S : \mathrm{Fin}\,n \to \mathsf{Bool}$ contains a vertex $v$ with $S(v) = \mathsf{true}$ and $\deg_{G,S}(v) \le d$.
\end{definition}

\begin{theorem}[Degeneracy and Greedy $(\Delta + 1)$-Coloring]
\leavevmode
\begin{enumerate}
\item Every $d$-degenerate finite graph $G$ is $(d + 1)$-colorable (\texttt{degeneracy\_coloring}).
\item Every finite graph $G$ is $\Delta(G)$-degenerate (\texttt{isDegenerate\_maxDeg}) and hence $(\Delta(G) + 1)$-colorable (\texttt{greedy\_coloring\_bound}).
\end{enumerate}
\end{theorem}
\begin{proof}
We prove by induction on $m$ that every subset $S$ with $|S| \le m$ admits a proper partial $(d+1)$-coloring (\texttt{degeneracy\_partial\_coloring}). If $S$ is empty, any constant map suffices. Otherwise choose $v \in S$ with $\deg_{G,S}(v) \le d$, and let $S' = S \setminus \{v\}$. Since $|S'| < |S|$, the induction hypothesis supplies a proper partial coloring $c'$ on $S'$. The list of colors assigned by $c'$ to neighbors of $v$ in $S'$ has length at most $\deg_{G,S'}(v) \le \deg_{G,S}(v) \le d$, so \texttt{exists\_free\_color} yields a color $\mathrm{col} \in \mathrm{Fin}(d+1)$ unused by those neighbors. Updating $c'$ at $v$ to $\mathrm{col}$ preserves properness on $S$. Taking $S = V$ completes (1). For (2), every vertex satisfies $\deg_{G,S}(v) \le \deg_G(v) \le \Delta(G)$.
\end{proof}

Next we formalize walks as an inductive relation $\mathrm{Walk}\,G\,u\,v\,\ell$ (length $\ell$ from $u$ to $v$), closed under concatenation and reversal, and define the component equivalence relation $\mathrm{SameComp}\,G\,u\,v \iff \exists \ell,\,\mathrm{Walk}\,G\,u\,v\,\ell$.

\begin{theorem}[Brooks-Style Slack Reduction]
Let $G$ be a finite graph and $d \ge 1$. Suppose $\deg_G(v) \le d$ for all $v \in \mathrm{Fin}\,n$, and every connected component contains a vertex $r$ with $\deg_G(r) < d$. Then $G$ is $(d - 1)$-degenerate (\texttt{isDegenerate\_of\_slack}), and therefore $d$-colorable (\texttt{brooks\_slack\_coloring}).
\end{theorem}
\begin{proof}
Let $S \subseteq \mathrm{Fin}\,n$ be nonempty and pick $v \in S$. By hypothesis there is a vertex $r$ in the component of $v$ with $\deg_G(r) < d$. If $r \in S$, then $\deg_{G,S}(r) \le \deg_G(r) \le d - 1$. Otherwise $r \notin S$; following a walk from $v \in S$ to $r \notin S$ yields a boundary edge $xy$ with $x \in S$ and $y \notin S$ (\texttt{walk\_boundary\_edge}). Because $y$ is counted in $\deg_G(x)$ but not in $\deg_{G,S}(x)$, we have $\deg_{G,S}(x) < \deg_G(x) \le d$, hence $\deg_{G,S}(x) \le d - 1$. Applying \texttt{degeneracy\_coloring} with $(d - 1) + 1 = d$ finishes the proof.
\end{proof}

\section{Bipartite Two-Colorability and Odd Cycles}

A graph is \emph{bipartite} (\texttt{IsBipartite G}) if there exists $\mathrm{side} : \mathrm{Fin}\,n \to \mathsf{Bool}$ such that adjacent vertices lie on opposite sides. This is immediately equivalent to $2$-colorability (\texttt{bipartite\_iff\_two\_colorable}).

We represent a closed walk as a nonempty list $vs$ of vertices with consecutive entries (modulo $|vs|$) adjacent (\texttt{IsClosedWalkList}), and a \emph{simple cycle} (\texttt{IsSimpleCycle}) as a duplicate-free closed walk of length at least $3$.

\begin{theorem}[K\"onig's Characterization \cite{konig1936}]
For any finite simple graph $G$, the following are equivalent:
\begin{enumerate}
\item $G$ is $2$-colorable (\texttt{Colorable G 2}).
\item $G$ contains no odd-length closed walk (\texttt{two\_colorable\_iff\_no\_odd\_closed\_walk}).
\item $G$ contains no simple odd cycle (\texttt{two\_colorable\_iff\_no\_odd\_cycle}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1) $\Rightarrow$ (2), induction on a walk shows that in any proper $2$-coloring $c$, we have $c(u) = c(v) \iff \ell \equiv 0 \pmod{2}$ (\texttt{Walk.parity\_of\_two\_coloring}); hence every closed walk has even length.

For (2) $\Rightarrow$ (1), assume $G$ has no odd closed walk. Choose for each vertex $u$ the minimum-index vertex $\mathrm{rep}(u)$ in its connected component (\texttt{exists\_min\_in\_pred}). Adjacent vertices share the same component representative. Define $c(v) = 0$ if there exists an even-length walk from $\mathrm{rep}(v)$ to $v$, and $c(v) = 1$ otherwise. If an edge $uv$ received the same color with common representative $r = \mathrm{rep}(u) = \mathrm{rep}(v)$, then there exist walks $r \to u$ of length $a$ and $r \to v$ of length $b$ of the same parity (both even if $c(u) = c(v) = 0$, or both odd if $c(u) = c(v) = 1$ since no even walk exists in that case). Concatenating $r \to u \to v \to r$ yields a closed walk of length $a + 1 + b$, which is odd, a contradiction.

For (2) $\Leftrightarrow$ (3), we prove \texttt{hasOddCycle\_iff\_hasOddClosedWalk}. Every simple odd cycle yields an odd closed walk directly. Conversely, given an odd closed walk list $vs$, if $vs$ has no duplicates then irreflexivity rules out $|vs| = 1$, so $|vs| \ge 3$ and $vs$ is a simple odd cycle. Otherwise some vertex repeats at indices $i < j$, splitting the closed walk into two closed arcs of lengths $j - i$ and $|vs| - (j - i)$. Since their sum $|vs|$ is odd, one arc is a strictly shorter odd closed walk, and induction on length produces a simple odd cycle.
\end{proof}

\begin{corollary}[Forests Are $2$-Colorable]
Define a finite graph $G$ to be a \emph{forest} (\texttt{IsForest G}) if it contains no simple cycle. Every finite forest is $2$-colorable (\texttt{forest\_two\_colorable}).
\end{corollary}

As a concrete witness separating triangle-freeness from $2$-colorability, we define the $5$-cycle $C_5$ (\texttt{cycle5}) and verify that it is triangle-free (\texttt{cycle5\_triangleFree}), not $2$-colorable via its length-$5$ closed walk (\texttt{cycle5\_not\_two\_colorable}), and $3$-colorable via \texttt{greedy\_coloring\_bound} (\texttt{cycle5\_three\_colorable}).

\section{The Mycielski Construction}

Given a simple graph $G$ on $\mathrm{Fin}\,n$, the \emph{Mycielskian} $M(G)$ (\texttt{mycielski G}) is a simple graph on $\mathrm{Fin}(2n + 1)$ partitioned into:
\begin{itemize}
\item original vertices $\mathrm{orig}(u) = u$ for $u \in \{0, \dots, n - 1\}$ (\texttt{origV}),
\item shadow vertices $\mathrm{shadow}(u) = n + u$ for $u \in \{0, \dots, n - 1\}$ (\texttt{shadowV}),
\item a single apex vertex $\mathrm{apex} = 2n$ (\texttt{apexV}).
\end{itemize}
Edges are defined by: $\mathrm{orig}(u)$ connects to $\mathrm{orig}(v)$ and $\mathrm{shadow}(v)$ iff $uv \in E(G)$; shadow vertices form an independent set; and $\mathrm{apex}$ connects to every shadow vertex $\mathrm{shadow}(u)$ and to no original vertex.

\begin{theorem}[Mycielski's Construction \cite{mycielski1955}]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$ and every $k \in \mathbb{N}$:
\begin{enumerate}
\item If $G$ is triangle-free, then $M(G)$ is triangle-free (\texttt{mycielski\_triangleFree}).
\item If $G$ is $k$-colorable, then $M(G)$ is $(k + 1)$-colorable (\texttt{mycielski\_colorable}).
\item If $G$ is not $k$-colorable, then $M(G)$ is not $(k + 1)$-colorable (\texttt{mycielski\_not\_colorable}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), we check all vertex-type triples in $M(G)$. Since $\mathrm{apex}$ is adjacent only to shadow vertices and shadow vertices form an independent set, no triangle contains $\mathrm{apex}$ or two shadow vertices. A triangle among three original vertices is a triangle in $G$, and a triangle $\{\mathrm{orig}(u), \mathrm{orig}(v), \mathrm{shadow}(w)\}$ requires $uv, uw, vw \in E(G)$, also forming a triangle in $G$.

For (2), given a proper $k$-coloring $c$ of $G$, assign color $c(u)$ to both $\mathrm{orig}(u)$ and $\mathrm{shadow}(u)$, and assign the fresh color $k$ to $\mathrm{apex}$. Every edge either joins two vertices inheriting adjacent colors from $G$ or joins a shadow vertex (color $< k$) to $\mathrm{apex}$ (color $k$).

For (3), suppose for contradiction that $c : \mathrm{Fin}(2n+1) \to \mathrm{Fin}(k+1)$ is a proper $(k+1)$-coloring of $M(G)$, and let $\alpha = c(\mathrm{apex})$. Define the recoloring $c' : \mathrm{Fin}\,n \to \mathrm{Fin}(k+1)$ by
\[
c'(u) = \begin{cases}
c(\mathrm{shadow}(u)) & \text{if } c(\mathrm{orig}(u)) = \alpha, \\
c(\mathrm{orig}(u)) & \text{otherwise.}
\end{cases}
\]
Because $\mathrm{apex}$ is adjacent to every $\mathrm{shadow}(u)$, we have $c(\mathrm{shadow}(u)) \ne \alpha$, so $c'$ avoids $\alpha$ everywhere. Moreover, for any edge $uv \in E(G)$, both endpoints cannot carry color $\alpha$ on their original copies; if neither does, properness follows from $\mathrm{orig}(u)\,\mathrm{orig}(v) \in E(M(G))$; if $c(\mathrm{orig}(u)) = \alpha$ and $c(\mathrm{orig}(v)) \ne \alpha$, properness follows from $\mathrm{shadow}(u)\,\mathrm{orig}(v) \in E(M(G))$ (and symmetrically). Deleting $\alpha$ via the injective compression map \texttt{dropColor} yields a proper $k$-coloring of $G$, contradicting the hypothesis.
\end{proof}

Iterating $M$ from $K_2$ defines the Mycielski sequence $M_0 = K_2$, $M_{t+1} = M(M_t)$ (\texttt{mycielskiSeq}).

\begin{corollary}[Triangle-Free Graphs of Arbitrarily High Chromatic Number]
For every $t \in \mathbb{N}$, the graph $M_t$ has exactly $3 \cdot 2^t - 1$ vertices (\texttt{mycielskiSeq\_size}), is triangle-free (\texttt{mycielskiSeq\_triangleFree}), and has exact chromatic number $t + 2$: it is $(t+2)$-colorable and not $(t+1)$-colorable (\texttt{mycielskiSeq\_exact\_chromatic}). Consequently, for every $k \in \mathbb{N}$, there exists a finite triangle-free graph that is not $k$-colorable (\texttt{exists\_triangleFree\_high\_chromatic}).
\end{corollary}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{GraphColoring.lean} (1{,}337 lines, 53{,}783 bytes) compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} summarizes a representative subset of the 28 \texttt{\#print axioms} checks recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Pigeonhole principle & \texttt{pigeonhole} & \texttt{propext, Classical.choice, Quot.sound} \\
Free color existence & \texttt{exists\_free\_color} & \texttt{propext, Classical.choice, Quot.sound} \\
$0$-colorable iff empty & \texttt{zero\_colorable\_iff\_empty} & \emph{none} \\
$1$-colorable iff edgeless & \texttt{one\_colorable\_iff\_edgeless} & \texttt{propext, Classical.choice, Quot.sound} \\
Clique lower bound & \texttt{clique\_le\_chromatic} & \texttt{propext, Classical.choice, Quot.sound} \\
Triangle-free iff no $K_3$ & \texttt{triangleFree\_iff\_not\_hasClique\_three} & \texttt{propext, Classical.choice, Quot.sound} \\
Degeneracy coloring & \texttt{degeneracy\_coloring} & \texttt{propext, Classical.choice, Quot.sound} \\
Greedy $(\Delta+1)$ bound & \texttt{greedy\_coloring\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Slack degeneracy & \texttt{isDegenerate\_of\_slack} & \texttt{propext, Classical.choice, Quot.sound} \\
Brooks slack coloring & \texttt{brooks\_slack\_coloring} & \texttt{propext, Classical.choice, Quot.sound} \\
Bipartite iff $2$-colorable & \texttt{bipartite\_iff\_two\_colorable} & \texttt{propext, Classical.choice, Quot.sound} \\
Walk parity & \texttt{Walk.parity\_of\_two\_coloring} & \texttt{propext, Classical.choice, Quot.sound} \\
No odd closed walk & \texttt{two\_colorable\_iff\_no\_odd\_closed\_walk} & \texttt{propext, Classical.choice, Quot.sound} \\
No odd cycle & \texttt{two\_colorable\_iff\_no\_odd\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
Forests $2$-colorable & \texttt{forest\_two\_colorable} & \texttt{propext, Classical.choice, Quot.sound} \\
$C_5$ not $2$-colorable & \texttt{cycle5\_not\_two\_colorable} & \texttt{propext, Classical.choice, Quot.sound} \\
Mycielski triangle-free & \texttt{mycielski\_triangleFree} & \texttt{propext, Classical.choice, Quot.sound} \\
Mycielski upper bound & \texttt{mycielski\_colorable} & \texttt{propext, Classical.choice, Quot.sound} \\
Mycielski lower bound & \texttt{mycielski\_not\_colorable} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact size $3\cdot 2^t - 1$ & \texttt{mycielskiSeq\_size} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact $\chi(M_t) = t+2$ & \texttt{mycielskiSeq\_exact\_chromatic} & \texttt{propext, Classical.choice, Quot.sound} \\
Mycielski's theorem & \texttt{exists\_triangleFree\_high\_chromatic} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Selected entries from the Lean~4.37.1 kernel axiom audit of \texttt{GraphColoring.lean} (namespace \texttt{GraphColoring}; full 28-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}